\documentclass[11pt]{article}
\usepackage[a4paper,margin=24.5mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Restart-density thresholds in on-shell tensor-wave recognition},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}

\newcommand{\norm}[1]{\left\|#1\right\|}
\title{Restart-density thresholds in on-shell tensor-wave recognition}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\\texttt{lintao\_mailbox@163.com}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We consider calibrated tensor-wave records of smooth curvature-gradient action corrections compatible with fixed mixed Einstein--FLRW matter histories. Each record starts from a prescribed longitudinal curve and contains the full transverse and time continuum. For $m$ preset restart curves and absolute noise $\delta$, we establish uniform matching minimax orders for the action, kinetic coefficient and friction coefficient under a fixed small action-amplitude prior. A real, two-moment packet propagated by a triangular physical kernel supplies simultaneous lower bounds. Initial-label regularity and a relative weak-wave identity give matching upper bounds on a fixed covering geometry. The transition to continuum precision requires and is achieved by restart density of order $\delta^{-1/(r+2)}$, where $r$ is the action regularity. These results do not concern finite scalar sample counts or unrestricted gravitational dynamics.
\end{abstract}

\section{Model, resources and result}
Use metric signature $(-+++)$ and gravitational Lagrangian $(R+F(R,Z))/(2\kappa)$ with $Z=\nabla_aR\nabla^a R$ and known $\kappa>0$. The matter action is the sum of two independent shift-symmetric kinetic monomials $X_1^3+X_2^4$, $X_i=-\nabla_a\phi_i\nabla^a\phi_i/2$. For positive homogeneous $X$, pressure and density of $X^p$ are $X^p$ and $(2p-1)X^p$, respectively. Fix the actual expanding flat Einstein FLRW branches with both densities positive, without matter recalibration. Write
\begin{align}
 x&=\kappa\rho_1>0,\quad y=\kappa\rho_2>0,\quad S=x+y,\quad H=\sqrt{S/3},\nonumber\\
 R&=2x/5+4y/7,\quad A_0=12x/25+32y/49,\quad Z=-3SA_0^2,\nonumber\\
 V&=-H\big(\tfrac{18}{5}x\partial_x+\tfrac{24}{7}y\partial_y\big),\qquad
 W=\tfrac47\partial_x-\tfrac25\partial_y .
 \label{eq:state}
\end{align}
These follow from the Einstein trace and conservation laws $\dot\rho_i=-3H(1+w_i)\rho_i$ with $w_1=1/5,w_2=1/7$. In particular $V$ is physical time, $VR=-3HA_0<0$, $WR=0$, $WZ<0$. Use \emph{actual} coordinates
$z=R,\ \xi=\log y-\tfrac{20}{21}\log x-\xi_0$, centered transversely at $(x,y)=(1,1)$ by $\xi_0=0$. For fixed $(z,\xi)$ the equation $z=2x/5+(4/7)e^{\xi+\xi_0} x^{20/21}$ is strictly increasing in $x>0$, with nonzero derivative. Thus $V=v\partial_z$, $W=w\partial_\xi$ with $v,w$ smooth and nonzero; $WZ\ne0$ also proves the nonsingularity of $(R,Z)$.

Fix a sufficiently small product box about the indicated density point, with a larger attained compact coordinate rectangle and fixed smooth margins. The target $J$ is a fixed interior nondegenerate rectangle. The prior consists of smooth real $F$ with exact homogeneous matching on the larger box with the same metric and matter histories, $\norm{F}_{C^r}\le M$ for integer $r\ge5$, $M>0$, fixed small $\norm{F}_{C^0}\le\varepsilon_0$, and
\[
 U=F_R-2\nabla_a(F_Z\nabla^a R),\quad g=VU,\quad K=1+U\ge\mu,\qquad 0<\mu<1 .
\]
All norms refer to fixed compact attained domains, equivalent under the calibrated smooth coordinate change; strict slack around Einstein gravity is assumed. Smallness is only needed on the action amplitude, not the derivative cap. Let $k\ne0$ be a known fixed comoving tensor wavenumber. Each start resets $a(0)=1$, $h(0)=0$, $h'(0)=1$ with $h$ the actual unforced linear TT polarization. A menu consists of at most $m$ predetermined values $z_j$, with all transverse labels $\xi$ in a fixed strip and all legal times on a fixed common horizon at each start. Errors in raw $h$ are bounded pointwise by $\delta$; there are no measured derivatives. Locations may depend on $\delta,m$ but not on data.

For the upper, require the legal start interval to contain an all-start compact rectangle in $(z,\xi)$ surrounding $J$ with a fixed common forward time horizon and a margin allowing short common-future strips. It also contains a fixed right curve whose histories traverse a common larger rectangle containing $J$ and two separated holonomy-weight intervals. All these can be fixed before data in a sufficiently small box about $(1,1)$: $v<0$ bounded away from zero gives a common traversed segment, and the nonzero holonomy derivative established below gives the two separated weights. Choose the transverse width and longitudinal lengths small compared with the common time on which $h'\ge1/2$; shrink $J$ inside that segment with fixed margins. All stipulated histories lie inside the larger matching region. A legal interval containing only one right curve is not assumed to provide the all-start grid. The lower does not need this grid coverage, merely the target segment and the larger common physical domain.

Define targetwise minimax error as infimum over such menus and estimators of the worst sup-norm target error on $J$ over the fixed prior and all admissible deterministic error reports.
\begin{theorem}[Sharp joint phase]
For all $m\ge1$ and sufficiently small $0<\delta<1$, with constants independent of both $m$ and $\delta$, put
\[
 \mathcal B(\delta,m)=\max\{\delta^{1/(r+2)},\ \min(\delta^{1/(r+3)},(m+1)^{-1})\}.
\]
Then the optimized errors on the covering geometry satisfy
\[
 {\rm risk}_m(U)\asymp \mathcal B^{r+2},\quad
 {\rm risk}_m(g)\asymp \mathcal B^{r+1},\quad
 {\rm risk}_m(F)\asymp \mathcal B^r .
\]
The lower holds for \emph{every} legal preset menu, even without all-start grid coverage, and a single pair of laws witnesses all three separations at the governing scale. A fixed covering-curve-plus-grid menu achieves the upper simultaneously.
\end{theorem}
The joint scale has a bounded-restart plateau, an intermediate $m^{-1}$ scale, and a continuum plateau. Across all three targets a uniform continuum-order bound requires $m+1\gtrsim \delta^{-1/(r+2)}$ and an optimized menu of this order suffices. The quantity $m$ counts entire reset curves and not scalar observations.

\section{Exact homogeneous and tensor equations}
We derive the physical identities used throughout. Varying the correction integrand gives the metric correction tensor
\[
 E_{ab}=-\tfrac12g_{ab}F+F_Z R_aR_b+U R_{ab}
       +(g_{ab}\Box-\nabla_a\nabla_b)U .
\]
Indeed $\delta Z=R_aR_b\delta g^{ab}+2\nabla^a R\nabla_a\delta R$, and integrating the second term by parts yields the multiplier $U$ of $\delta R$. The usual integration of the Ricci variation gives the displayed second derivative terms. On the homogeneous background $\dot H=R/6-2S/3$, $H^2=S/3$, the only independent correction components are temporal and spatial diagonal. In terms of $g=VU$, they are
\begin{align*}
 E_{00}&=F/2+p^2F_Z-3(\dot H+H^2)U+3Hg,\\
 E_{ij}/g_{ij}&=-F/2+(\dot H+3H^2)U-Vg-2Hg,
 \qquad p^2=-Z=(VR)^2.
\end{align*}
With $A=(R+2S)/3$ and $B=(R-4S)/3$, setting these to zero is equivalent to
\begin{equation}\label{eq:physical}
 F=AU-2Vg-4Hg,\qquad p^2F_Z=BU+Vg-Hg.
\end{equation}
After eliminating $Vg$ and using $WF=F_ZWZ$, put $Y=(U,g)^T$ and obtain
\begin{gather}
 Y_z=M_0Y+d_0F,\qquad F_\xi=cF+\beta Y,\label{eq:goursat}\\
 M_0=\frac1v\begin{pmatrix}0&1\\ A/2&-2H\end{pmatrix},
 \quad d_0=\begin{pmatrix}0\\-1/(2v)\end{pmatrix},
 \quad (c,\beta)=\frac{WZ}{wp^2}\left(-\tfrac12,\tfrac{R-2S}{2},-3H\right).
 \nonumber
\end{gather}

We need the converse, since $U$ and $g$ cannot be treated as free artificial observation variables. Any smooth solution of \eqref{eq:goursat} satisfies $g=VU$ and both identities \eqref{eq:physical}, with actual $F_Z$. Let $U_{\rm def}=F_R-2\nabla_a(F_Z\nabla^aR)$. The homogeneous divergence, $VZ=-2(VR)V^2R$, and the chain rule give
\[
 (VR)U_{\rm def}=VF+2V(p^2F_Z)+6Hp^2F_Z.
\]
Substitute \eqref{eq:physical}, in particular $F+2p^2F_Z=(R-2S)U-6Hg$, and subtract $(VR)U$. The result is
\[
 (VR)(U_{\rm def}-U)=(-2VS+6HB)U+
                   (R-2S-6VH-6H^2)g=0
\]
using $VS=H(R-4S)$, $VH=R/6-2S/3$. Since $VR\ne0$, $U_{\rm def}=U$. Thus solutions are exact same-background actions, not a linearization of the homogeneous equations.

For the transverse traceless perturbation of the spatial metric write the mixed polarization matrix as $h^i{}_j$. Its first scalar curvature perturbation and the perturbation of $Z$ vanish (the background scalar is homogeneous and the tensor perturbation is traceless, transverse and purely spatial). The scalar multipliers have zero first tensor perturbation: the divergence in $U$ is that of a homogeneous temporal vector, and the tensor variation of its temporal component and volume determinant vanishes. For a Fourier polarization, the mixed spatial Ricci variation is
$\tfrac12(h''+3Hh'+k^2a^{-2}h)$, whereas the mixed connection variation in
$-\nabla^i\nabla_jU$ gives $\tfrac12(VU)h'$. This follows by expanding $g^{ik}\Gamma^0_{kj}=H\delta^i_j+\tfrac12(h')^i{}_j$ to first order. The homogeneous scalar matter stress is proportional to $\delta^i_j$ in mixed spatial indices and has zero tensor variation. Adding the Einstein term to the correction tensor therefore gives the actual calibrated equation
\begin{equation}\label{eq:tt}
 h''+(3H+g/K)h'+k^2a^{-2}h=0.
\end{equation}
Equivalently for the unobserved physical momentum $P_h=Kh'$,
\begin{equation}\label{eq:momentum}
 h'=P_h/K,\qquad P_h'=-3HP_h-K k^2a^{-2}h,\qquad
 (h(0),P_h(0))=(0,K(s)).
\end{equation}
This cancellation is exact. Single-scalar Horndeski perturbation theory provides a distinct related context (e.g.\ Bellini and Sawicki \cite{BS}); here the needed identities are specialized to the actual action and the stipulated physical histories.

\section{A smooth physical triangular kernel}
For lower bounds prescribe $Y(b,\xi)=0$ at a fixed right endpoint $b$ of the enlarged coordinate box and $F(z,0)=f(z)$ supported in an interior fixed longitudinal target segment. Let $P(z,s;\xi)$ be the fundamental matrix for $M_0$ in \eqref{eq:goursat} and $D(z,s;\xi)=P(z,s;\xi)d_0(s,\xi)$. Variation of constants yields
\[
 Y(z,\xi)=-\int_z^b D(z,s;\xi)F(s,\xi)\,ds,\qquad D_1(z,z;\xi)=0.
\]
The latter is the first component of $d_0$. There are smooth kernels, independent of $f$,
\begin{align}
 F(z,\xi)&=a(z,\xi)f(z)+\int_z^b B_0(z,s,\xi)f(s)\,ds,\nonumber\\
 Y(z,\xi)&=\int_z^b C(z,s,\xi)f(s)\,ds,\quad C_1(z,z,\xi)=0.
 \label{eq:triangle}
\end{align}
To justify full smoothness, on each $C^q$ space of scalar pairs $(a,B_0)$ on the interval and closed triangle, use the product representing multiplication-plus-Volterra composition:
\[
 (a,B_0)(a',B_0')=
 \Big(aa',\,a(z)B_0'(z,s)+B_0(z,s)a'(s)+
             \int_z^s B_0(z,u)B_0'(u,s)\,du\Big).
\]
Every derivative through fixed order $q$ of the integral is bounded by products of $C^q$ norms, including endpoint terms. Thus this is a Banach algebra after a fixed norm rescaling. Solve $S'(\xi)=(c,-\beta D)S(\xi)$ from $S(0)=(1,0)$ by the convergent Picard integral series, bounded by an exponential series on the full fixed interval in either direction. Solutions in different $C^q$ spaces agree in $C^0$ by uniqueness. Smooth coefficients yield mixed $\xi$ derivatives by differentiating the ODE. Applying the solution operator to $f$ gives $F$ in \eqref{eq:triangle}; Fubini gives
\[
 C(z,s)=-D(z,s)a(s)-\int_z^s D(z,u)B_0(u,s)\,du.
\]
In particular $C_1$ vanishes on the diagonal and is bounded by $C|s-z|$ there and throughout the triangle. All fixed derivative bounds are independent of $f$ and packet width. By the physical converse above the constructed fields are same-background corrections; a fixed smooth cutoff equal to one on a neighborhood of the stipulated domain extends the action without affecting compatibility.

\section{Real two-moment packets and a uniform lower}
Choose $\psi\in C^\infty_c(-1,1)$ real, equal to $u^2/2$ on $[-1/2,1/2]$, put $\chi=\psi''$, so $\chi=1$ on that central interval and
\[
 \int\chi(u)\,du=0,\qquad \int u\chi(u)\,du=0.
\]
For center $z_*$ with $[z_*-\ell,z_*+\ell]$ in the fixed interior target segment, prescribe
\[
 f(z)=\lambda\ell^r\chi((z-z_*)/\ell).
\]
Here $0<\ell\le\ell_0$ and $\lambda>0$ is fixed small. Derivatives through $r$ are bounded by $C\lambda$ uniformly since $\ell\le1$; \eqref{eq:triangle} and differentiation of its integral (including endpoint terms involving derivatives through $r-1$) give the uniform physical $C^r$ bound, after changing coordinates and the fixed cutoff. Its amplitude is $O(\lambda\ell^r)$.

Inside the packet, the integral for $Y$ has length at most $2\ell$ and $|C_1(z,s)|\le C|s-z|$, giving $g=O(\lambda\ell^{r+1})$, $U=O(\lambda\ell^{r+2})$. Both are exactly zero to the right. To the left the integral covers the whole packet; expand $C_i(z,s,\xi)$ in $s$ about $z_*$ through degree one. The two exact moments remove these terms and the bounded second derivative controls the remainder, giving both components $O(\lambda\ell^{r+3})$ on the whole left region. Consequently
\begin{gather}
 \norm{U}_\infty\le C\lambda\ell^{r+2},\quad
 \norm{g}_\infty\le C\lambda\ell^{r+1},\qquad
 \sup_\xi\int |U(z,\xi)|\,dz\le C\lambda\ell^{r+3}.
 \label{eq:packet}
\end{gather}
Choose $\lambda,\ell_0$ once to retain the positive kinetic factor and fixed amplitude and derivative caps. The true on-shell action has $F(z,0)=\lambda\ell^r$ on the central interval. There \eqref{eq:goursat} gives
\[
 g_z=(AU-F)/(2v)-2Hg/v\ge c\lambda\ell^r,\qquad
 U_{zz}=g_z/v-gv_z/v^2\le-c'\lambda\ell^r
\]
using $v<0$, the fixed smooth coefficients and \eqref{eq:packet}. Integrating the first inequality and using the midpoint second difference of the second over $[z_*,z_*+\ell/4]$ yields
$\norm{g}_J\ge c\lambda\ell^{r+1}$ and $\norm{U}_J\ge c\lambda\ell^{r+2}$. Also $\norm{F}_J\ge\lambda\ell^r$. This is one simultaneous physical pair with GR, not an alias of auxiliary fields.

Compare the actual state $(h,P_h)$ of \eqref{eq:momentum} with GR at the same starting state. The canonical initial difference is $(0,U({\rm start}))$, since it is $h'(0)$ that is calibrated. The coefficient matrices differ by $O(|U|)$ pointwise on true histories, both uniformly bounded, including the inverse kinetic factor by $K\ge\mu$. Duhamel with GR propagator and the bounded true perturbed solution yields
\[
 \sup_t|h_F(t)-h_{\rm GR}(t)|
 \le C\big(|U({\rm start})|+\int|U(z(t),\xi)|\,dt\big).
\]
Since $v$ is bounded away from zero, the last integral is $O(\lambda\ell^{r+3})$ by \eqref{eq:packet}. This is an exact comparison, with no linearization or ignored normalization at the start. Raw sup error is $O(\ell^{r+3})$ for starts off the packet, and $O(\ell^{r+2})$ without that exclusion.

Given any $m$ preset positions, a fixed target segment of length $L$ has a gap of length at least $L/(m+1)$ after sorting the selected positions there with endpoints. Take the gap midpoint $z_*$ and
\[
 \ell_1=\min(\ell_0,L/[8(m+1)],(\delta/C_1)^{1/(r+3)})
\]
with fixed sufficiently large $C_1$. The packet excludes every start, even for positions depending on noise. The laws GR and $F$ admit the identical GR report at all chosen curves under noise $\delta$. A second construction with fixed interior center and $\ell_2=c\delta^{1/(r+2)}$ for fixed small $c>0$ gives indistinguishability even for the full start continuum. Both have uniform constants; $\max(\ell_1,\ell_2)\asymp\mathcal B$. Select the larger construction and use the triangle inequality on every estimator's common-report output. This proves the simultaneous lower bounds.

\section{Relative weak-wave comparison and physical holonomy}
We prove the two comparison bounds used in the optimized upper. On a compact common history the exact longitudinal equations give
\[
 V^2U=(AU-F)/2-2HVU.
\]
Initial $U,g$ uniformly bounded by the action cap, recursive differentiation controls time derivatives of $U$ through $r+2$. Thus $g/K$ is $C^{r+1}$ in physical time and $h$ uniformly $C^{r+3}$; by calibration there is a single short fixed interval where $h'\ge1/2$ for all laws. Along any one common history, for two worlds set $u=K_1-K_2$, $\theta=u/K_2$, $s=h_1-h_2$, $b_h=3H$, $c_h=k^2/a^2$. Subtracting exact equations gives
\begin{equation}
 (K_1s')'+b_h K_1s'+c_hK_1s=-K_2h_2'\theta'.
 \label{eq:relative}
\end{equation}
Indeed the moved terms against $h_2$ reduce to $-h_2'(u'-uK_2'/K_2)$. This is relative, not a linearized equation.

For the single covering right curve, write $e=\|s\|_\infty$ on that curve. Divide \eqref{eq:relative} by $K_2h'_2$, integrate once from zero time, and integrate the remaining term containing $s'$ by parts (the coefficient has uniformly bounded first derivative). Using $s(0)=s'(0)=0$ gives
\[
 \theta(t)-\theta(0)=-K_1s'/(K_2h'_2)+O(e).
\]
Write $\theta_*(\xi)=\theta(0,\xi)$, $E=u-\theta_* K_2$ on the common traversed region. For any fixed smooth compact longitudinal test $\varphi$, $s'=v\partial_z s$ along the known trajectory, so integration by parts gives
\begin{equation}
 \left|\int\varphi E\,dz\right|\le C_\varphi e.
 \label{eq:weak}
\end{equation}
There is no pointwise $O(e)$ bound assumed for $E$. By integration by parts, the same holds for tests against $VE,V^2E$; e.g. $\int\varphi V^2E=\int[v(\varphi v)_z]_z E$.

For all-start data, let $e=\sup|s|$ across the common start rectangle and horizon. Choose a small subbox with common future strip within $h'_2\ge1/2$ for every needed start along a given transverse orbit. In true flow time choose any normalized nonnegative compact smooth weight $\rho$ in that common future, let $\Phi(t)=\int_t^\tau\rho(\sigma)\,d\sigma$ in elapsed time from the given start. Multiply \eqref{eq:relative} by $\psi=\Phi/(K_2h'_2)$ and integrate twice by parts:
\[
 -\theta({\rm start})+\int\rho\,\theta\,dt
 =\int[-(K_1\psi')'+(b_hK_1\psi)'-c_hK_1\psi]s\,dt .
\]
Boundary terms vanish from calibration at 0 and $\Phi=\Phi'=0$ at $\tau$; all multiplier derivatives uniformly bounded for the fixed shifted weight family. The future average is identical for neighboring fresh starts on that orbit; subtract to obtain $\theta(z,\xi)=\theta_*(\xi)+O(e)$ on the subbox, with $\theta_*$ at any fixed anchor there. Thus $E=u-\theta_* K_2$ is pointwise $O(e)$, and the same weak estimate \eqref{eq:weak} follows. Geometric margins allow a fixed small subbox containing the target and two separated holonomy weights. The common future need not contain the starting point itself. More than one such subbox, if needed, uses a fixed overlap chain: the linear bound for $\theta$ on one overlap anchors the next averaged transport. All domains/weights chosen independently of the laws.

The physical transverse equation controls $\theta_*$. From \eqref{eq:physical} write $Q_i=-2Vg_i-4Hg_i$, $N_i=Vg_i-Hg_i$. Applying $W$ to $F_i/A$, using $WR=0$ and actual $F_Z$, gives
\[
 \partial_\xi(F_i/A)=c_* U_i+\nu N_i+Q_i(1/A)_\xi,\qquad
 \nu=\frac{WZ}{w A p^2},\quad c_*=\nu B-A_\xi/A .
\]
Here $B=(R-4S)/3$. Direct substitution of \eqref{eq:state} gives
\[
 c_*=-\frac{63xy(2352x^2+5005xy+2600y^2)}
 {(x+y)(14x+15y)(147x+200y)^2},\quad
 (c_*)_z(1,1)=-64102986045/97544745946568\ne0.
\]
Thus two fixed separated nonnegative normalized compact longitudinal weights $\varphi_L,\varphi_R$ can be chosen so that their averages of $c_*$ differ by at least $g_0>0$ uniformly in $\xi$ on the small fixed strip. For either weight set $Z_i=\int\varphi F_i/A\,dz$, $a_\varphi=\int\varphi c_*\,dz$. Since $V\theta_*=0$ one has $\Delta g=\theta_*g_2+VE$ and $\Delta Vg=\theta_*Vg_2+V^2E$. Apply \eqref{eq:weak} to the actual difference identities to get
\[
 \Delta Z=\theta_*(1+Z_2)+O(e),\qquad
 (\Delta Z)'_\xi=\theta_*(a_\varphi+(Z_2)'_\xi)+O(e).
\]
The first uses \eqref{eq:physical}; the second uses its displayed transverse equation. In each all known compact test derivatives are bounded, and $Z_2'$ is bounded by the prior. Set $D_2=1+Z_2$; for small fixed action amplitude $|Z_2|\le\varepsilon_0/A_{\min}\le\epsilon$ where $\epsilon<1/4$. Differentiating the true quotient $Y_\varphi=\Delta Z/D_2$ cancels the $Z_2'$ contribution up to its known $O(e)$ error and gives
\[
 Y_\varphi'=(a_\varphi/D_2)Y_\varphi+O(e),\qquad
 \theta_*=Y_\varphi+O(e).
\]
No differentiation of a remainder. For fixed transverse endpoints $\xi_a<\xi_b$, the two weights produce transport multipliers $\exp(\int_{\xi_a}^{\xi_b}a_\varphi/D_2)$ whose difference is bounded below: their coefficient gap differs from $g_0$ by at most $2\|c_*\|_\infty\epsilon/(1-\epsilon)$, less than $g_0/2$ for the fixed small amplitude cap. Bounded coefficients and a positive interval length make the exponentials uniformly separated. The same $\theta_*(\xi_b)$ must obey both transport equations with $O(e)$ errors, forcing $\theta_*(\xi_a)=O(e)$; propagation gives $\|\theta_*\|_\infty=O(e)$. This is the needed relative holonomy lock, including its true denominator.

For the all-start case $E=O(e)$ then yields $u=O(e)$. For the single curve use the earlier raw derivative relation $E=-(K_1/h'_2)s'+O(e)$. With true $C^{r+3}$ time regularity, a fixed-size polynomial stencil of mesh $\eta$ bounds $s'$ by $C(e/\eta+\eta^{r+2})$ from the actual difference sup norm (Taylor polynomial exactness and scaled remainder), so $\eta\asymp e^{1/(r+3)}$ gives $u=O(e^{(r+2)/(r+3)})$. Again this is a modulus proof on actual pairs, not measuring noisy derivatives. On a slightly enlarged domain within the margins the same estimates hold. Using the uniform physical $C^{r+2}$ longitudinal bounds for $u$ and interpolation of its actual values gives $|Vu|\le C(d/\eta+\eta^{r+1})$, $|V^2u|\le C(d/\eta^2+\eta^r)$ whenever $\|u\|\le d$. Take $\eta\asymp d^{1/(r+2)}$ and invoke $\Delta F=Au-2V^2u-4HVu$. Thus for $a=2,1,0$ corresponding to $U,g,F$, the pairwise modulus is $C e^{(r+a)/(r+3)}$ from just the covering curve, and $C e^{(r+a)/(r+2)}$ from full actual all-start records. Zero error follows by continuity of the estimate, positive large errors by prior bounds.

\section{Joint optimized upper from initial-label regularity}
The same exact longitudinal equations raise true $U$ to uniform $C_z^{r+2}$ on fixed strips. Indeed differentiating $Y_z=M_0Y+d_0 F$ gives $Y$ through $r+1$ in $z$, then $U_z=g/v$ yields one further derivative. No transverse regularity gain claimed. The known flow $z(t;z_0,\xi)$ and calibrated $a(t;z_0,\xi)=\exp(\int_0^tH\,dt)$ are smooth in initial $z_0$ on the specified common compact horizon. In \eqref{eq:momentum} its coefficients and actual initial value $(0,K(z_0,\xi))$ therefore have uniform $C_{z_0}^{r+2}$ bounds by kinetic positivity. Differentiating this linear integral equation in initial label and inducting with Gronwall gives a uniform $C_{z_0}^{r+2}$ bound on actual $h(t;z_0,\xi)$ at all such times and transverse labels.

Include the right covering curve, and for $m\ge r+4$ use remaining $m-1$ uniformly spaced nodes spanning the fixed all-start interval. Two consistent worlds have raw difference at every grid node at most $2\delta$. At any initial label choose $r+2$ consecutive nodes with distance $O_r(m^{-1})$, one-sided at endpoints. Polynomial reproduction for degree $r+1$ and its uniformly bounded scaled evaluation weights gives a sup bound for the actual difference at all labels,
\[
 e_{\rm all}\le C(\delta+(m+1)^{-(r+2)}).
\]
Taylor remainder follows from the true derivative bound above. This extends only over the stipulated common horizon and start strip, not unobserved starts outside them. The all-start comparison on this rectangle and the covering curve comparison now give targetwise feasible-set diameter
\[
 C\min\{\delta^{(r+a)/(r+3)},(\delta+(m+1)^{-(r+2)})^{(r+a)/(r+2)}\}.
\]
For the finitely many smaller $m$, use the single curve, reducing the fixed $\delta_0$ if needed. Since $\delta^{1/(r+2)}\le\delta^{1/(r+3)}$, the elementary identity $\min(Y,\max(X,Z))=\max(X,\min(Y,Z))$ for $X\le Y$ converts this bound into $C\mathcal B^{r+a}$. Selecting any consistent admissible law yields the minimax upper for actual noisy reports. This completes the proof.

\section{Scope and related work}
Curvature-derivative actions and scalar-tensor formulations were investigated in \cite{NYM}; linear cosmological perturbation parameterizations were developed in \cite{BS}. Our inverse result concerns a restricted, exact mixed on-shell model and its calibrated perturbation equation. The positive-noise rate distinguishes adding fresh longitudinal starts from refining time tags on an existing curve. A fixed number of starts cannot improve the noise exponent, while the intermediate count regime can. Grid coverage is a real condition on the upper. The signed moment packet gives a lower even without that coverage. No inference about general relativity from all conceivable observations, stability of additional dynamical sectors, arbitrary large-amplitude priors, finite total scalar samples, private randomized or adaptive starts, or actual experimental hardware follows from the theorem.

\paragraph{AI assistance.} ChatGPT assisted mathematical derivation, proof checking and drafting. Exact Python diagnostics supplement the analytic arguments. The named author is responsible for the results.


\begin{thebibliography}{9}
\bibitem{NYM} A. Naruko, D. Yoshida and S. Mukohyama, Gravitational scalar-tensor theory, Class. Quantum Grav. \textbf{33}, 09LT01 (2016), arXiv:1512.06977.
\bibitem{BS} E. Bellini and I. Sawicki, Maximal freedom at minimum cost: linear large-scale structure in general modifications of gravity, JCAP 07 (2014) 050, arXiv:1404.3713.
\end{thebibliography}
\end{document}